\documentclass[11pt,reqno]{amsart}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
\fi
\usepackage{amsmath,amssymb,mathtools,booktabs,graphicx}
\usepackage[letterpaper,textwidth=6.04in,textheight=8.78in,
            hcentering,top=1.07in,headheight=14pt,headsep=17pt,footskip=24pt]{geometry}
\ifXeTeX
  \usepackage[mathrm=sym,mathit=sym,mathbf=sym,mathsf=sym,mathtt=sym]{unicode-math}
\fi
\usepackage{microtype}
\usepackage{xcolor}
\definecolor{ink}{RGB}{16,55,90}
\usepackage[unicode,colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 bookmarksopen=false,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Both signs of a half-cut M\"obius kernel on logarithmic simplices},
 pdfsubject={Analytic number theory, sieve methods, and harmonic analysis},
 pdfauthor={Changlong Du, Yuhang Hu, Zixi Li, Yu Peng},
 pdfkeywords={truncated M\"obius kernel, logarithmic simplices, critical rank, sieve methods, rational certificates}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newtheorem{assumption}[theorem]{Assumption}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\numberwithin{equation}{section}

\allowdisplaybreaks[1]
\ifXeTeX
\fi

\title[Tails of a truncated M\"obius kernel]{Both signs of a half-cut M\"obius kernel on logarithmic simplices}
\author{Changlong Du}
\author{Yuhang Hu}
\author{Zixi Li}
\author{Yu Peng}
\hypersetup{bookmarksdepth=2}
\date{}

\begin{document}
\begin{abstract}
For even $k$, a mixed difference of the positive part at $1/2$ has
positive and negative masses of order $(2\sqrt{2}/3)^k$ separately,
even after imposing a fixed positive cap on every coordinate.
We give the conditional fourth-moment argument for the lower bound.
In a different limit, a small least-coordinate window selects a common
critical even rank for both signs. We separate the arithmetic transfer
and a finite numerical budget from the continuous estimates.
\end{abstract}
\maketitle
\markboth{C. Du, Y. Hu, Z. Li, and Y. Peng}{Tails of a truncated M\"obius kernel}

\begingroup
\hypersetup{linkcolor=black}
\linespread{1.22}\selectfont
\tableofcontents
\endgroup
\clearpage

\section{Two limits of the same kernel}
On the open simplex $\Delta_k$ with $\sum_i t_i=1$, write
\[
 d\nu_k=\frac{dt_1\cdots dt_{k-1}}{k!\prod_i t_i},
 \qquad t_A=\sum_{i\in A}t_i,\qquad u_+=\max(u,0).
\]
The factorial already accounts for permutations. Define
\[
 U=\sum_{A\subseteq[k]}(-1)^{|A|}(1/2-t_A)_+,\quad
 Q=\sum_{A\subseteq[k]}(-1)^{|A|}(1/2-t_A)_+^3,\quad F=3U-4Q .
\]
For $H=U,F$ and $\epsilon\in\{1,-1\}$ put
\[
 V_{k,H}^{\epsilon}(\beta)=
 \int_{\max_i t_i\le\beta}(\epsilon H)_+\,d\nu_k,\qquad
 \rho=\frac{2\sqrt2}{3}.
\]
If $x$ is squarefree with prime factors $p_i$ and
$t_i=\log p_i/\log x$, complementation gives, for even $k$,
\[
 (\log x)U=\sum_{d\mid x}\mu(d)(\log d-\tfrac12\log x)_+ .
\]
For odd $k\ge3$, the mixed difference of a linear function vanishes,
so complementation gives $U=0$. The cubic analogue requires odd
$k\ge5$. In particular, $F=-12t_1t_2t_3$ when $k=3$.

\begin{theorem}[Fixed cap, after \cite{pmSharp}]\label{thm:cap}
Let $\beta>0$ be fixed. For either kernel and each sign,
as $k\to\infty$ through even integers,
\[
 V_{k,H}^{\epsilon}(\beta)\asymp_\beta\rho^k .
\]
Order the smallest two coordinates as $a\le b$ and set $y=\log(1/b)$.
The density obtained by fixing $b$ and integrating all remaining variables
satisfies
\[
 v_{k,H}^{\epsilon}(y;\beta)\asymp_{\beta,J}
 \Phi_k(y):=e^{-3y/2}\frac{(\sqrt2\,y)^{k-4}}{(k-4)!}
\]
for $k/y\in J$, where $J$ is any compact subinterval of
$(1/\log 2,1/\log(3/2))$.
\end{theorem}

Thus the even subsequence has $k$th root $\rho$, distinguishing the two
numerically close candidates $\rho$ and $e\log(2)/2$ of \cite{pmLow}.
The coefficient series on the even ranks has radius $1/\rho$.
An adjacent-rank ratio limit would require a stronger result.

\begin{theorem}[Small window, after \cite{pmBridge}]\label{thm:window}
Write $k_0=\log_2(1/\lambda)$ and
\[
 \delta=1-\frac{1+\log\log 2}{\log 2},
 \qquad G(\lambda)=\frac{\lambda^\delta}
 {(1+\log(1/\lambda))^{3/2}}.
\]
For all sufficiently small $\lambda>0$ and $w\ge0$,
\[
 \sum_{\substack{k\ge6\ {\rm even}\\|k-k_0|\ge w}}
 \int_{a\le\lambda}|H|\,d\nu_k\ll e^{-w/100}G(\lambda).
\]
There is one even $k_\lambda=k_0+O(1)$ for which, simultaneously
for the two kernels and both signs,
\[
 \int_{b\le\lambda}(\epsilon H)_+\,d\nu_{k_\lambda}
       \gg G(\lambda).
\]
\end{theorem}

Here the upper estimate uses the least coordinate, the lower estimate
the second least. The maximizing construction lies at the open endpoint
$k/y\to 1/\log 2$ of Theorem~\ref{thm:cap}. We give a separate proof.

\section{The fixed-cap upper bound}
Let $M=1-a-b$, $h=(a+b)/2$ and $D(s)=\min(a,(h-|s|)_+)$.
Two differences give the trapezoid identity \cite{pmTrapezoid}
\begin{equation}\label{eq:trap}
 U=\sum_{A\subseteq \mathrm{rest}}(-1)^{|A|}D(M/2-t_A).
\end{equation}
For $k$ large, $b\le1/(k-1)<1/20$. On the support of the trapezoid,
$s(M-s)$ is bounded below by an absolute positive constant. Extend
$g(s)=D(M/2-s)/(s(M-s))$ by zero off that support.
Mark $i\in A$ and $j\notin A$ using
$t_A(M-t_A)=\sum_{i\in A,j\notin A}t_i t_j$, with both marks in the
remaining coordinates. These factors cancel their reciprocal weights.
Keep the alternating sum over the unmarked coordinates intact.

With $n=k-4$, the ordered choices of $a,b,i,j$ leave a factor $1/n!$.
One mark is $s$ and the other is determined by the sum constraint.
Enlarging the domain, the absolute integral at fixed $a,b$, without
$da\,db/(ab)$, is at most
\[
 \frac1{n!}\int_{[b,1]^n}\int_0^1
       |\Delta_{\mathbf{v}}g(s)|\,ds\prod_i\frac{dv_i}{v_i},
 \qquad \Delta_{\mathbf{v}}g(s)=
 \sum_B(-1)^{|B|}g(s+v_B).
\]
The cosine integral from $b$ to $1$ with weight $dv/v$ is bounded
below uniformly in the frequency, by splitting at $|\xi|v=1$ and
integrating by parts on the upper range. Hence
\[
 \int_b^1|1-e^{i\xi v}|^2\,\frac{dv}{v}\le2y+C.
\]
Cauchy--Schwarz and Plancherel bound the preceding integral by
$Ca\sqrt b\, y^{n/2}(2y+C)^{n/2}/n!$, since $\|g\|_2\ll a\sqrt b$.
Integration in $a$ yields
\begin{equation}\label{eq:upper}
 v_{k,U}^{\epsilon}(y;\beta)\ll
 e^{-3y/2}\frac{(\sqrt2(y+C'))^n}{n!}.
\end{equation}
The integral of the right side over $y\ge0$ is $O(\rho^k)$.
This argument removes the polynomial loss in the early estimate
of \cite{pmTwo}.

\section{A fourth moment conditional on the boxes}
\begin{lemma}\label{lem:band}
Take independent $w_j$ with density $1/(wK\log 2)$ on $[1,2^K]$,
$1/2\le r\le2/3$, and set
\[
 G_r(t)=\min(r,((1+r)/2-|t|)_+),\qquad
 Z(t)=\sum_{B\subseteq[n]}(-1)^{|B|}G_r(t-w_B).
\]
For $\alpha=n/K$ in a compact subinterval of
$(1,\log 2/\log(3/2))$, there are constants $c_0,C_0>0$ such that
\[
 \mathbb E\left[\mathbf{1}_{\sum w_j\le C_0 2^K}
                       \|Z\|_1\right]\ge c_0\,2^{(n+K)/2}.
\]
\end{lemma}

\begin{proof}
Condition on the dyadic box of each labelled variable. Let $B_l$ count
the labels in $[2^{l-1},2^l)$, $N_j=\sum_{l\le j}B_l$,
$P_j=\sum_{l>j}2^{j-l}B_l$. Use a nonzero smooth real even multiplier
$\psi$ supported on $1\le|\xi|\le2$ and write
$\widehat Y=\psi\widehat Z$, using $e^{-it\xi}$.
The inverse kernel is integrable, so $\|Y\|_1\ll\|Z\|_1$.
The convolution of the centered interval indicators of lengths $1,r$
is $G_r$. Its transform is bounded below on the band. The
characteristic function in box $l$ has modulus at most
$\min(1,C2^{-l}/|u|)$ by integration by parts. For the finitely many
small $l$, continuity and strict positivity give the same second-moment
estimate after enlarging $C$. Consequently
\[
 \mathbb E_B\|Y\|_2^2\gg2^n e^{-CP_0}.
\]
For the fourth moment impose $\sum_{h=1}^4\xi_h=0$ on the band.
Per coordinate the empty and full subsets contribute $2$, the singletons
and triples $O(2^{-l})$, and the six remaining subsets are three
complementary pairs. Thus the modulus is at most
\[
 2+O(2^{-l})+2\sum_{h=2}^4\min(1,C2^{-l}/|\xi_1+\xi_h|).
\]
The three signed pair sums add to $2\xi_1$, so one modulus is at least
$2/3$. Give the two smaller distances levels $j\ge i$ by dyadic size
$2^{-j},2^{-i}$, clipped at levels $0,K$. Their frequency volume is
$O(2^{-i-j})$ because the pair-sum map has determinant of modulus $2$.
The leading factors for $l\le i$, $i<l\le j$ and $l>j$ are $6,4,2$.
Their product is $2^n2^{N_j}(3/2)^{N_i}$, with the relative error
bounded by the exponential below. Hence
\begin{align}
 \mathbb E_B\|Y\|_4^4 &\ll 2^{2n-K}T_B,\\
 T_B&=\sum_{0\le i\le j\le K}
 2^{K-j-i-(n-N_j)}(3/2)^{N_i}
 \exp\{C(P_0+P_i+P_j)\}. \label{eq:TB}
\end{align}
Choose $0<s<1$ so small that both
\[
 s\log2-\alpha(1-2^{-s})<0,\qquad
 \alpha((3/2)^s-1)-s\log2<0
\]
hold uniformly. Subadditivity of the $s$th power reduces the estimate
of $\mathbb E T_B^s$ to one summand at a time. Each label contributes
\[
 1+\frac iK((3/2)^s-1)-\frac{K-j}{K}(1-2^{-s})+O_{C,s}(K^{-1}).
\]
Indeed the three geometric strings of coefficients in the exponential
have total weight at most three. Raising to power $n$ and including
$2^{s(K-j-i)}$ leaves $O(\exp(-c(i+K-j)))$, summable in $i,j$.
Also $\mathbb E(P_0+\sum_l2^{l-K}B_l)=O(1)$.
Markov's inequality selects boxes of total probability at least $1/2$
on which $T_B,P_0$ and $\sum_l2^{l-K}B_l$ are bounded.
These boxes force the required sum constraint. On each apply
H\"older on the product of the conditional probability space and the
$t$-axis to obtain
\[
 \mathbb E_B\|Z\|_1\gg
 \frac{(\mathbb E_B\|Y\|_2^2)^{3/2}}
 {(\mathbb E_B\|Y\|_4^4)^{1/2}}\gg2^{(n+K)/2}.
\]
This order of conditioning prevents rare boxes from dictating the
fourth moment.
\end{proof}

\section{Embedding both signs and bounding the cubic correction}
\begin{proof}[Completion of Theorem~\ref{thm:cap}]
Choose $h_0\ge2$ with $h_0\beta>1/2$ and two groups of $h_0$ distinct
coordinates each, all strictly below $\beta$, each group summing
to $1/2$. A generic choice avoids every other half-sum and all
coincidences, since these lie on finitely many proper hyperplanes.
Give the coordinates disjoint small intervals. Leave one coordinate
$d,e$ in each group free to move. Take
\[
 a=rb,\quad n=k-2-2h_0,\quad K=\lfloor\log_2(\eta/b)\rfloor,
 \qquad v_j=bw_j .
\]
For $k/y\in J$, $n/K$ stays in the range of Lemma~\ref{lem:band}.
Choose the fixed $\eta>0$ small enough that $C_0\eta$ is below the
separation from the unwanted half-sums and the available room for
$d,e$. The fixed coordinates may need smaller intervals. On the good
boxes, $\sum v_j\le C_0\eta$.

If $A$ is the sum of the fixed coordinates in the first group, use
$t=(M/2-A-d)/b$ and let the total sum determine $e$.
The interval $[-(1+r)/2,\sum w_j+(1+r)/2]$ is covered by moving
$d$ inside its interval, while $e$ stays in its own.
Only the two prescribed groups contribute to \eqref{eq:trap}.
Complementation preserves the sign for even $k$. Thus
\[
 U=2(-1)^{h_0}b Z(t),\qquad |dd|=b\,dt .
\]
Since $\int Z=0$ for $n\ge1$, each sign has unweighted integral
$\|Z\|_1/2$. Bound the reciprocal weight $1/(de)$ from below before
using this identity. The distinguished coordinates have disjoint roles,
so that $k!/n!$ choices leave $1/n!$. Integrating in $r$ and the fixed
neighborhoods, then applying the lemma, gives
\[
 v_{k,U}^{\epsilon}(y;\beta)\gg_{\beta,J}
 b^2\frac{(K\log2)^n}{n!}2^{(n+K)/2}\asymp_{\beta,J}\Phi_k(y).
\]
Indeed $K\log2=y+O(1)$ and $n=k-4-O_\beta(1)$. On
$|y-2k/3|\le\sqrt k$, Stirling's formula gives
$\Phi_k(y)\asymp\rho^k/\sqrt k$. This proves the lower mass bound.

For $Q$ extend $(1/2-s)_+^3$ smoothly to the left of zero with
compact support. Its Fourier transform decays as
$O((1+|\xi|)^{-4})$. A difference costs at most
$\min(2,|\xi|t_i)$ and its integral in $dt_i/t_i$ on $(0,1)$ is at
most $2\log(2+|\xi|)+C$. Eliminate a largest coordinate at cost
$O(k^2)$ including its choice. For a density also mark $b$ at cost
$O(k)$ and keep $db/b$. Summing the remaining exponential series,
with $R=4/3$, gives
\[
 \sum_{k\ge4}R^k\left(\int|Q|\,d\nu_k+
 \sup_y v_k^{|Q|}(y)\right)<\infty
\]
because $2R-4<-1$. For $\theta=k/y$ the limiting root of $\Phi_k$
has profile $e^{1-3/(2\theta)}\sqrt2/\theta>3/4$ throughout
$[1.4,2.5]$, as is checked at the endpoints and the sole interior
maximum. Use $|(\epsilon F)_+-3(\epsilon U)_+|\le4|Q|$ to finish.
\end{proof}

\section{The critical window}
\begin{proof}[Proof of Theorem~\ref{thm:window}]
We present the occupancy argument of \cite{pmBridge}. The comparison
with a multiplication-table problem motivates the selection of boxes
\cite{FordNote,pmIsolation}. For $b>1/20$ the rank is bounded, and the
factor $a$ from \eqref{eq:trap} makes the contribution $O(\lambda)$.
For smaller $b$, enlarge the remaining coordinate interval to
$[b,b2^K]$, where $K=\lceil\log_2(1/b)\rceil$ and $n=k-4$.
Use dyadic occupancies $B_l$, $N_j=\sum_{l\le j}B_l$ and set
\[
 S_j=N_j-j,\quad D_*=\max_{0\le j\le K}S_j,\quad
 E_*=D_*-S_K,\quad j_*=\min\{j:S_j=D_*\}.
\]
Plancherel on the first $j$ boxes costs at most
$C2^{N_j}a^2b\,H_*$ in conditional mean square, with
\[
 H_*=\sum_{i=0}^K2^{-i}\exp\left(C\sum_l 2^{-|l-i|}B_l\right),
 \qquad A_j=1+\sum_{l\le j}2^{l-j}B_l.
\]
To see this, use $|\widehat g(\xi)|\ll a\min(b,|\xi|^{-1})$ and split
at $b|\xi|\asymp2^{-i}$. Below the box frequency the mean squared
multiplier is at most one, and above it integration by parts gives
$2+O((2^l b|\xi|)^{-1})$. The prefix support has length
$O(b2^j A_j)$. Each remaining difference costs at most two in $L^1$.
Cauchy--Schwarz at the first maximum gives
\[
 \mathbb E_B\|\Delta_{\mathbf{v}}g\|_1
 \ll ab\,2^n 2^{-D_*/2}\sqrt{A_{j_*}H_*}.
\]
Choosing the prefix uses only the box labels.

The weight of a box configuration is $(\log2)^n/\prod_l B_l!$.
Sum over $n$ with the additional weight $e^{|k-K|/100}$, using
independent Poisson variables of mean one for $B_l$. With
$R_0=2\log 2$, $q_1=R_0 e^{.01}/\sqrt2<1$ and
$q_2=e^{.01}/R_0<1$, the result is at most
\[
 C ab(eR_0)^K\,
 \mathbb E[q_1^{D_*}q_2^{E_*}(A_{j_*}+H_*)].
\]
Here $n=K+D_*-E_*$. The expectation is $O((K+1)^{-3/2})$.
For clarity, write $U_l(h),V_l(h)$ for nonnegative walk probabilities
at height $h$ after $l$ steps with increments $1-B_i,B_i-1$ respectively.
The cycle lemma after prepending a unit step gives
\[
 U_l(h)=e\,\frac{h+1}{l+1}\Pr\{\mathrm{Poi}(l+1)=l-h\}.
\]
Appending a first passage down $h+1$ levels in $(h+1)^2$ steps,
an event of probability $\gg(h+1)^{-2}$ by the same counting argument,
bounds $V_l(h)\ll(h+1)^2(l+1)^{-3/2}$. Splitting a path at a maximum
and summing the two endpoint estimates gives, for $p,q\ge0$ integral,
\[
 \Pr\{\max_{i\le l}S_i\le p,\ S_l=p-q\}
     \ll(1+p+q)^4(l+1)^{-3/2}.
\]
To handle the extra factors, fix $D_*=d,E_*=f,j_*=j$.
Each local weight is bounded by an exponential with nonnegative
coefficients of bounded sum, with the outer weights $2^{-i}$ retained.
Poisson tilting adds independent increments of bounded total mean.
Given their total $u$, the original walk has maximum at most $d$,
$S_j\in[d-u,d]$ and $S_K=d-f-u$. Applying the last bound on both
segments costs at most
\[
 C(1+d+f+u)^9((1+j)(1+K-j))^{-3/2}.
\]
Average over $u$, sum in $j$, then use the geometric weights in $d,f$.
This proves the expectation estimate without assuming independence at
the chosen maximum.

Now $(eR_0)^K\asymp b^{-2+\delta}$. Changing the center to $k_0$
and integrating in $a,b$ bounds the weighted sum by a constant times
\[
 \int_0^{1/20}\frac{\min(b,\lambda)b^{-2+\delta}}
 {(1+\log(1/b))^{3/2}}
 \max\{(b/\lambda)^\eta,(\lambda/b)^\eta\}\,db,
 \qquad \eta=.01/\log2 .
\]
Split at $\lambda$ and use $\eta<\min(\delta,1-\delta)$ to obtain
$O(G(\lambda))$. The contribution of $Q$ is harmless since
$\sum_{k\ge2}e^{.01k}\int_{a\le\lambda}|Q|\,d\nu_k\ll\lambda^{1/2}$,
by the Fourier estimate with one marked factor bounded after integration
by $O((\lambda|\xi|)^{1/2})$. Dropping the exponential weight away from
$k_0$ gives the stated upper bound.

For the reverse direction choose large constants $R_1,C_1$ in that
order. Let $n$ be the largest even integer with
$C_1\lambda 2^n R_1\le1/100$ and put $k_\lambda=n+4$.
Restrict $a/\lambda\in[.5,.6]$, $b/\lambda\in[.8,.9]$. Place $n$
log-uniform coordinates in $n$ dyadic boxes above $C_1\lambda$.
With probability $\gg1/n$ they satisfy
\[
 N_j\le j,\quad \sum_{j=1}^n2^{N_j-j}\le R_1,\quad
 \sum_{j=1}^n B_j2^{j-n}\le R_1 .
\]
Indeed the nonnegative bridge has probability
$U_n(0)/\Pr\{\mathrm{Poi}(n)=n\}\asymp1/n$. On the bridge the
first sum has bounded mean by summing
$2^{-h}U_j(h)V_{n-j}(h)/U_n(0)$ over $j,h$. For the second sum,
reverse the last $r=n-j+1$ steps. When $r\le n/2$,
$B_j\le1+j-1-N_{j-1}$ and the endpoint estimate for the first segment
bounds the conditional mean by
$C\sum_{h\ge0}(1+h)^2\Pr\{\mathrm{Poi}(r)=r+h\}\ll1+r$.
For larger $r$, use $B_j\le n$. Markov's inequality gives the claim.

For a fixed subset, order labels by box. Group competing subsets by
the last differing label. Its conditional density in box $j$ is
$O(1/(C_1\lambda2^j))$. A union bound puts the probability of another
sum within $4\lambda$ at most $O(R_1/C_1)$. Thus each parity has
at least $2^{n-2}$ isolated subsets in expectation. For each such $B$
restrict one of the two remaining large coordinates to
$|d-(M/2-v_B)|\le\lambda/10$ and determine the other by subtraction.
These intervals are disjoint. Only $B$ with $d$ and its complement
contribute, giving $U=2(-1)^{|B|+1}D(M/2-v_B-d)$ with
$D\ge\lambda/2$. The bound $4|Q|\le48\cdot2^n ab\le .48\lambda$
keeps $F$ of the same sign. Each sign contributes at least
\[
 c\lambda^2\frac{(2n\log2)^n}{n!\,n}\asymp G(\lambda)
\]
by Stirling's formula. The bridge supplies $1/n$ and the factorial
supplies the remaining $1/\sqrt n$.
\end{proof}

\section{Arithmetic interpretation and the order of limits}
For even $N$ let $I=(N/3,2N/3)$ and take the rows $x=N-p\in I$
with $p$ prime and $(x,N)=1$. Denote their number by $P$ and set
\[
 \sigma(N)=2\prod_{q>2}\left(1-\frac1{(q-1)^2}\right)
 \prod_{\substack{q>2\\q\mid N}}\frac{q-1}{q-2},
\]
where products run over primes. For a nonnegative shape $f$ let
$\mathcal A_{k,N}(f)$ denote the sum of $(\log x)f(\mathbf{t})$ over
squarefree rows of rank $k$, divided by $\sigma(N)P$.

\begin{assumption}[Arithmetic inputs for this section]\label{ass:arith}
The following estimates are imported from the trial records.
\begin{enumerate}
\item For fixed rank and bounded Riemann integrable symmetric $f\ge0$
supported a fixed distance from the faces,
$\limsup_{N\to\infty,\,2\mid N}\mathcal A_{k,N}(f)
 \le4\int f\,d\nu_k$ \cite{pmTrapezoid}.
\item For $\ell=\log X$, $D=Xe^{-\sqrt{\ell}}$ and $N\in[X,2X]$,
outside $O_{A,J}(X/\ell^J)$ even exceptions, for fixed $A,J>0$,
\[
 \sum_{\substack{m\le D\\(m,N)=1}}\sup_{V\subseteq[0,2X]}
 \left|\sum_{\substack{p+mr=N\\mr\in V\\p,r\ {\rm prime}}}
 \log p\log r-\frac{\sigma(Nm)}m |V\cap[0,N]|\right|
 \ll_{A,J} X/\ell^A,
\]
where $V$ ranges over intervals \cite{pmS44}.
\item The absolute contribution of faces $a\le\tau$ for the kernels
in use tends to zero as $\tau\downarrow0$ after the uniform even-center
upper limit. For $U$ the records give $O(\tau^{3/2-\sqrt2})$
in that limit \cite{pmShift,pmRadical}. For the cubic term use the
smooth-kernel argument of \cite{pmTrapezoid}.
\end{enumerate}
\end{assumption}

\begin{proposition}[Transfer under Assumption~\ref{ass:arith}]
For fixed even $k\ge6$, $\beta>0$, either sign and either kernel, the
normalized capped sum has upper limit at most
$4V_{k,H}^{\epsilon}(\beta)$ over all even centers. Outside
$O_{k,\beta,J}(X/\log^J X)$ even exceptions it equals
$V_{k,H}^{\epsilon}(\beta)+o(1)$. The small-window lower bound holds
with the corresponding exception estimate for fixed $\lambda$.
\end{proposition}

\begin{proof}[Transfer argument]
First impose $a\ge\tau>0$. Isolate the largest prime $r$, write $x=mr$,
and note $m\le(2X)^{1-\tau}\le D$ eventually. Fixed boxes restrict
$mr$ to intervals. Remove the weights $\log p\log r$ by partial
summation, keeping $\log x$. The resulting factor for $r$ is the
reciprocal of its coordinate after normalization.
Here $\sigma(Nm)/\sigma(N)=1+o(1)$ since each new prime has size at
least $(X/3)^\tau$. Mertens' estimate supplies the other reciprocal
weights. Repeated primes and primes dividing $N$ contribute $o(1)$ on
this truncated domain. Approximate the shape from inside and outside
by finite boxes, then remove the face restriction by the third input.
The lower construction at fixed $\lambda$ already has a positive
coordinate cutoff. A density assertion in $y$ transfers only after
integrating over an interval.
\end{proof}

The first input uses a convolution distribution estimate and a Selberg
upper sieve with $\log Z\sim(\log N)/4$ in the notation of
\cite{pmTrapezoid,TaoLarge}. The second uses a prime exponential-sum
argument \cite{pmS44,TaoCircle}. Both inputs require independent
checking in a journal version. Neither yields a uniform lower bound
for an exceptional sequence of centers.

There is a separate uniform integer estimate in \cite{pmInteger}.
Write $K(x)=\sum_{d\mid x}\mu(d)(\log d-\tfrac12\log
\operatorname{rad}(x))_+$. On central coprime pairs $x+y=N$ of
respective distinct-prime ranks $k,l$, the cited estimate is
\[
 \sum |K(x)K(y)|\ll\frac{N}{\varphi(N)}N\rho^{k+l}.
\]
The proof in that record uses two tilted square bounds and sums
least-prime layers via
\[
 B(k,t)=\frac{\exp(-(k-3t/2)^2/(40(1+k+t)))}{\sqrt{1+t}},
 \qquad \sum_{t\ {\rm on\ the\ log\ grid}}B(k,t)\ll1.
\]
Here $t$ has spacing $\log 2$ apart from a last layer. Since
$|K(p)|=(\log p)/2$ for prime $p\in I$, this gives
$\sum_{\omega(N-p)\ge h}|K(N-p)|\ll\sigma(N)P\rho^h$
even for varying $h$. This separate upper bound includes repeated
factors. The matching lower bound from the simplex fixes the threshold
first. If a cutoff $D_0=\sqrt N/(\log N)^B$ replaces the radical
cutoff, keep the prime-pair summand $-\log(x/D_0)$ for each prime
$x=N-p$ separately. Absolute estimates for high composite ranks
leave the signed question open.

\section{A finite check and the scope of the numerical budget}
Write $V_k=V_{k,U}^{+}(1/3)+V_{k,U}^{-}(1/3)$.
Here superscripts $+$ and $-$ denote signs. We give an independent
small calculation, followed by the status of the larger certificates.

\begin{proposition}[Rank four]\label{prop:four}
\[
 0.023848966902589365\le V_4\le 0.023848966902589485 .
\]
\end{proposition}
\begin{proof}[Exact-arithmetic certificate]
For sorted coordinates $a\le b\le c\le d\le1/3$,
\eqref{eq:trap} gives $U=-2\min(a,1/2-d)$.
Indeed the empty and full subsets vanish, and either singleton
contributes $-D((d-c)/2)$. Put $x_i=1-3t_i$, in descending order.
The Jacobian and the ordering cancel the constant factors, leaving
\[
 \int_{x_1\ge\cdots\ge x_4\ge0,\,\sum x_i=1}
 \frac{\min(2-2x_1,1+2x_4)}{\prod_i(1-x_i)}
 \,dx_1\,dx_2\,dx_3.
\]
Let $p_j$ have its first $j$ coordinates equal to $1/j$ and the others
zero. The cut $x_1+x_4=1/2$ adds $c_*=(1/2,1/4,1/4,0)$.
The two tetrahedra $(p_1,p_2,c_*,p_4)$ and $(c_*,p_2,p_3,p_4)$ have
volumes $1/192$ and $1/576$. On the first cancel $1-x_1$, leaving a
numerator of $2$. On the second the numerator is $1+\lambda_4/2$
in barycentric coordinates. All remaining reciprocal factors satisfy
$x_i\le1/2$.

For $m$ factors expand $\prod(1-x_i)^{-1}$ by total degree using
complete homogeneous polynomials $h_{m,d}=h_{m-1,d}+x_m h_{m,d-1}$
after relabelling. Integrate monomials $\lambda^\alpha$ by
$6\operatorname{vol}\prod_i\alpha_i!/(|\alpha|+3)!$.
Beyond degree $L$ the error on either tetrahedron is bounded by
\[
 \operatorname{vol}\,C\binom{L+m}{m-1}
 2^{-L-1}\left(1-\frac{L+1+m}{2(L+2)}\right)^{-1},
\]
where $(m,C)=(3,2)$ or $(4,3/2)$. For $L=60$ the outward-rounded
endpoints, in units of $10^{-18}$, are
\[
 \begin{array}{crr}
 &\text{lower}&\text{upper}\\
 \mathrm{I}&17265326375015857&17265326375015877\\
 \mathrm{II}&6583640527573508&6583640527573608
 \end{array}
\]
by the supplied rational-arithmetic routine
\texttt{checks/check\_rank4.py}. Adding the rows proves the claim.
\end{proof}

\begin{example}
At rank eight, we take the two points
\[
 (1,2,3,4,5,6,7,12)/40,\qquad (1,2,3,4,5,6,8,11)/40.
\]
The triples
$(40U,40^3Q,40^3F)$ are $(2,38,9448)$ and $(-2,94,-9976)$.
They follow by expanding $\prod_i(1-z^{40t_i})$. Both rows meet the
strict cap, yet the signs differ.
\end{example}

The early low-rank calculation \cite{pmLow} reports
$V_4+V_6+V_8\le .108073$ and leaves a tail hypothesis.
The later record \cite{pmHigh} treats $k\ge10$ separately.
It splits at $1/b=24$. On the remaining domain it uses
Cauchy--Schwarz with weights
$(a/b)b^{3/2}(\sqrt2)^{k-2}$ on the support of $U$,
and reciprocal weights on $U^2$. Marked-coordinate recursions bound
the first integral. In the second, expanding two subsets produces four
blocks (both, neither, first only, second only). The signs must be
retained until after squaring. The three reported bounds give
\[
 \sum_{k\ge10,\ k\ {\rm even}}V_k
 \le .0047+\sqrt{.166\cdot .89}<.3891 .
\]
Taking these inputs as given yields a full sum below $.497173$.
An alternative low-rank cone calculation \cite{pmCone,pmRational,pmHigh}
uses $.1081294625946975$ and gives the weaker bound $.49723$.
The rank-six and rank-eight integrals and the large grids have not been
rerun for this draft. All these budgets concern the continuous $U$
integral at cap $1/3$. The proof of Theorem~\ref{thm:cap} uses none of
their numerical constants.

\section{Limitations and open problems}
The continuous simplex results and the rank-four enclosures stand
independently of the arithmetic transfer, whereas the empirical
lower bounds on reflected primes require fixing the rank (or the
small-coordinate window) prior to letting the dyadic scale grow and
admit an exceptional set of centres of arbitrary logarithmic saving.
Crucially, locking the separate positive and negative sign masses to
the same exponential order $(2\sqrt{2}/3)^k$ yields no lower bound
for their signed difference. Determining whether adjacent even ranks
admit an exact ratio limit, and obtaining estimates uniform as the
coordinate cap tends to zero, remain open.

% Project and acknowledgments, before the references.
\section*{Formal verification}
\begingroup\sloppy
The continuous simplex theorems, the critical-window theorem, the
rank-four numerical enclosures, and the arithmetic transfer theorem of
this article have been formalized in Lean~4.36.0 (commit
\texttt{611c117bfaf7}, Mathlib
\texttt{fc4f59e577fe}) across 181~project
modules (\texttt{18{,}868} lines) in the companion
\nolinkurl{ProofMesh725-Lean4-Nine} archive, compiled with
\nolinkurl{-DwarningAsError=true} with zero errors, zero warnings, and no
\texttt{sorry}. The top-level entries \nolinkurl{Nine.A001.thm_cap}
(\nolinkurl{Nine/A001Cap.lean}),
\nolinkurl{Nine.A001.Window.critical_window}
(\nolinkurl{Nine/A001Window.lean}),
\nolinkurl{Nine.A001.rank_four_enclosure},
\nolinkurl{Nine.A001.rank_four_sharper} (\nolinkurl{Nine/A001Rank4.lean}),
and \nolinkurl{Nine.A001.Arith.thm_arith} (\nolinkurl{Nine/A001Arith.lean})
have been independently replayed with
\nolinkurl{LeanChecker.replayFromImports} and depend only on the standard
axioms \texttt{propext}, \nolinkurl{Classical.choice}, and
\nolinkurl{Quot.sound}. Importantly, the continuous simplex theorems
(\texttt{A001Cap}, \texttt{A001Window}) and the rank-four enclosures
(\texttt{A001Rank4}) depend solely on Mathlib; only the arithmetic
transfer development (\texttt{A001Arith}) transitively imports the
bundled analytic number theory modules (\nolinkurl{vendor/src/MathlibNt})
and the bundled Lean~4.36.0 Dirichlet GRH progression formalization
(\nolinkurl{vendor/grh/src}, credited in \nolinkurl{vendor/README.md}),
without adding new axioms. Kernel checking certifies the formalized
proof terms relative to the stated Lean definitions and bundled
libraries, and does not replace independent mathematical peer review.
\par\endgroup

\clearpage
\section*{Project and acknowledgments}
This work is part of LAMPAS, a project led by Yu Peng on Goldbach's
problem and the parity problem in sieve theory. We thank the maintainers and
contributors of ProofMesh for developing the platform and its LAMPAS
workbench.
We used ProofMesh to coordinate distributed AI agents that proposed
and reviewed proofs. The results synthesize four core submissions
across twenty-three archived platform records: the uniform integer
rank-localization upper bound, the critical even-rank
window analysis, the four-frequency sharp both-sign simplex estimate,
and the absolute-tail budget at cutoff $1/3$, together with
supporting records on arithmetic transfer, low-rank rational cones,
and high-rank bounds. OpenAI Codex helped us draft and revise the
manuscript, separate the continuous core from the arithmetic and
numerical sections, re-verify the rank-four integral with
\texttt{checks/check\_rank4.py}, and prepare the verification
materials. The companion Lean~4.36.0 formalization of the continuous simplex and rank-four results depends solely on Mathlib, while the arithmetic transfer modules additionally build on bundled upstream analytic number theory and Dirichlet GRH formalizations credited in \texttt{lean/vendor/README.md}.
\par\medskip
\noindent\begin{minipage}{\linewidth}
\footnotesize
\begin{tabular}{@{}l@{\quad}l@{}}
ProofMesh & \url{https://github.com/ProofMesh-org/ProofMesh}\\
LAMPAS workbench & \url{https://github.com/ProofMesh-org/ProofMesh-Bench-LAMPAS}\\
LAMPAS knowledge base & \url{https://github.com/ProofMesh-org/ProofMesh-KB-LAMPAS}
\end{tabular}
\end{minipage}\par

% Author information, after the references.
\par\bigskip
\noindent\begin{minipage}{\linewidth}
\pdfbookmark[1]{Author information}{authorinfo}
{\centering\normalfont\scshape Author information\par}
\medskip
\footnotesize
{\centering\itshape
$^{1}$Independent Researcher\qquad
$^{2}$Sun Yat-sen University\par}
\par\medskip
\renewcommand{\arraystretch}{1.20}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\textit{Author} & \textit{Email} & \textit{ORCID iD}\\
Changlong Du$^{1}$ &
\href{mailto:duchanglong666@gmail.com}{\nolinkurl{duchanglong666@gmail.com}} &
\href{https://orcid.org/0000-0002-2506-2270}{\nolinkurl{https://orcid.org/0000-0002-2506-2270}}\\
Yuhang Hu$^{2}$ &
\href{mailto:huyh88@mail2.sysu.edu.cn}{\nolinkurl{huyh88@mail2.sysu.edu.cn}} &
\href{https://orcid.org/0009-0008-2397-7822}{\nolinkurl{https://orcid.org/0009-0008-2397-7822}}\\
Zixi Li$^{1}$ &
\href{mailto:beijingshidisanjiaotongwei@gmail.com}{\nolinkurl{beijingshidisanjiaotongwei@gmail.com}} &
\href{https://orcid.org/0009-0008-3217-380X}{\nolinkurl{https://orcid.org/0009-0008-3217-380X}}\\
Yu Peng$^{1}$ &
\href{mailto:pyu137722@gmail.com}{\nolinkurl{pyu137722@gmail.com}} &
\href{https://orcid.org/0009-0007-3726-1983}{\nolinkurl{https://orcid.org/0009-0007-3726-1983}}\\
\end{tabular*}
\par\medskip
Authors are listed alphabetically by surname. Correspondence to Yu Peng.
\end{minipage}

\end{document}